\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={On Dwork's logarithmic growth conjecture without solvability},pdfsubject={Growth of analytic solutions of p-adic differential equations},pdfkeywords={logarithmic growth, p-adic differential equations, small divisors}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\partial}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\title{On Dwork's logarithmic growth conjecture\\without solvability}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider a bounded differential system of rank $m$ on the open
$p$-adic unit disc whose space of analytic solutions has dimension $n>0$.
Dwork's (1973) logarithmic growth conjecture in Ohkubo's formulation
predicts that the coefficients of every such solution grow at most
as the $(n-1)$st power of their index. Dwork proved this bound for
$n=m$ and Ohkubo proved it for $n=m-1$. We show that it fails for
every other pair of dimensions. For each such pair a single scalar
equation over $\mathbb Q(t)$ has, at every prime, an analytic
solution space of dimension $n$ with a basis of growth orders $1,\ldots,n$.
The construction imposes one linear condition on polynomials in
a logarithm, excluding nonzero constants while preserving all higher
growth orders. More generally, one extra coordinate can select any
subspace of analytic solutions with its induced growth filtration.
At a fixed prime even regular singular systems of the given dimensions
can exceed any prescribed subexponential coefficient bound. In rank three
we also realize every real growth threshold at least one, with either
choice of endpoint. The results are formalized in Lean.
\end{abstract}


\section{Introduction}

If a linear differential system with bounded coefficients has just one line of solutions analytic on
the open $p$-adic unit disc, must those solutions be bounded?
For systems of rank two the answer is yes, by Ohkubo \cite{O}.
For order three consider the equation
\begin{equation}\label{eq:first}
 \frac{d}{dt}\left((1-t)\frac{d}{dt}
       \left(z'-\frac t2 z\right)\right)=0.
\end{equation}
At every prime it has exactly one analytic solution up to scalars.
Every nonzero such solution is unbounded. Indeed its logarithmic growth
is exactly one.

The construction starts with two functions, $1$ and $L=-\log(1-t)$.
They solve the equation for $z'-tz/2$. Of the two, only the constant
is bounded. Solving the remaining first-order equation on the whole
disc requires one linear condition on their span. This condition
excludes the constant, leaving a translate of the logarithm.
The growth survives because differentiation preserves boundedness.

\subsection{The dimension bound}
Let $K$ be a complete discretely valued field of mixed characteristic
$(0,p)$ with $\abs p=p^{-1}$. Write $\A$ for the ring of series
$\sum_{j\ge0}a_jt^j$ over $K$ satisfying
$\limsup_{j\to\infty}\abs{a_j}^{1/j}\le1$. For real $\delta\ge0$ put
\[
 \F_\delta=\left\{\sum a_jt^j\in\A:
             \sup_{j\ge0}\frac{\abs{a_j}}{(j+1)^\delta}<\infty\right\},
 \qquad \B=\F_0 .
\]
We use the maximum norm for vectors and matrices. A vector has
logarithmic growth at most $\delta$ if all entries belong to $\F_\delta$.
Growth exactly $\delta$ means that this bound holds and every smaller
nonnegative exponent fails.

For a system $Y'=MY$ with $M\in\operatorname{Mat}_m(\B)$ write
\[
 H=\{Y\in\A^m:Y'=MY\},\qquad H_\delta=H\cap\F_\delta^m,\qquad
 n=\dim_K H.
\]
Evaluation at zero is injective by coefficient recursion, so $n\le m$.
We assume $n>0$. The system is called solvable on the disc when $n=m$.
Multiplication by a bounded series preserves $\F_\delta$ by the
ultrametric inequality. Thus a change of basis in
$\mathrm{GL}_m(\B)$ preserves the filtration. This identifies $H_\delta$
with the filtration of horizontal sections of the free module with
connection $\dd-M$, where $\dd=d/dt$.

The question going back to Dwork \cite{D}, in the differential module
formulation of Ohkubo \cite[Conjecture~1.2]{P}, is whether
\begin{equation}\label{eq:question}
                         H_{n-1}=H .
\end{equation}
We use the numbering of the arXiv versions of \cite{Frob,O,P} and the finite
supremum convention of \cite[\S1]{O}. Ohkubo explicitly adapts the
question to bounded differential modules. It is this formulation we
address.

\begin{theorem}\label{th:classification}
Fix $K$ and integers $1\le n\le m$. Equality \eqref{eq:question} holds for
every bounded system of rank $m$ with analytic dimension $n$ if and only
if $m-n\le1$. The same criterion holds on restricting to systems over
$K(t)$ with bounded coefficients and only regular singularities.
\end{theorem}

All numbered results in this paper have been verified in Lean 4 without additional axioms. The formalization is publicly available in \cite{LeanFormalization}.

Dwork's solvable case is recorded in
Andr\'e \cite[Theorem~3.2.1]{A}. Ohkubo proved the rank-two case
\cite[Main Theorem]{O} and then the case $n=m-1$
\cite[Theorem~1.4(ii)]{P}. His Theorem~1.4(i) also gives the bound
when the $(m-n)$th subsidiary generic radius has limit strictly below
one at the boundary. That condition involves more information than
the dimensions. The failure in Theorem~\ref{th:classification} concerns
a bound imposed by the dimensions alone. The question is also distinct
from the specialization of growth polygons studied in \cite{A}.

For completeness, Appendix~\ref{sec:positive} proves the two known
positive cases. The argument explains the threshold. Successively removing solution directions leaves $n-1$
integrations. The $j$th coefficient of a primitive costs at most a
factor $j$, which gives the exponent in \eqref{eq:question}.
The Taylor coefficients of a divergent solution supply one large row
of a matrix.
When the analytic space has codimension one, that row determines its
moving hyperplane by successive approximation. In \eqref{eq:first} one
dimension is lost through divergence of a homogeneous solution and a
second through a condition on the inhomogeneous term.

\subsection{Two kinds of counterexample}
The first family keeps the equation fixed as the prime varies.

\begin{theorem}\label{th:scalar}
For $1\le n\le m-2$ consider the order-$m$ equation over $\Q(t)$
\begin{equation}\label{eq:family}
 \dd\big((1-t)\dd\big)^n
       \big(\dd-t/2\big)(\dd-1)^{m-n-2}z=0 ,
\end{equation}
where products denote composition. At every prime its companion
system has analytic dimension $n$ and
\[
                 \dim_K H_\delta=\min\{n,\lfloor\delta\rfloor\}
                 \qquad(\delta\ge0).
\]
\end{theorem}

Thus the growth orders in a basis adapted to the filtration are
$1,\ldots,n$. The second family allows the coefficients to depend on
the prime. Even with the positions of the singularities fixed, there
is then no subexponential bound common to all equations of the given
dimensions.

\begin{theorem}\label{th:excess}
Fix $p$, $1\le n\le m-2$, and real numbers $D_j\ge1$ with
$\log D_j=o(j)$. There exists a system of rank $m$ over $\Q_p(t)$
with bounded coefficients on the open unit disc and only regular
singularities, all in $\{1,-1,\infty\}$, with analytic dimension $n$
and an analytic solution having a coordinate $\sum u_jt^j$ for which
\[
                         \limsup_{j\to\infty}\frac{|u_j|_p}{D_j}=\infty .
\]
For $(m,n)=(3,1)$ one may take the companion system of a scalar
third-order equation ordinary at zero. The same assertions about the
solutions hold after extension to $K$.
\end{theorem}

For example, $D_j=\exp(\sqrt j)$ gives one analytic solution outside
every finite logarithmic growth space. Corollary~\ref{cor:jump} gives
a finer choice at finite growth, including irrational thresholds.
Nakagawa \cite[abstract]{N} gives an earlier
example of growth greater than the rank for the analytic factor $F$ of
a fundamental matrix $F(t)\exp(G(0)\log t)$ of $tY'=G(t)Y$.
Here the distinction between a singular and an ordinary centre matters.
A factor obtained by removing local exponents need not itself be a
matrix of horizontal sections. Our construction realizes large growth
in an actual solution at an ordinary centre.

Sections~\ref{sec:inverse}--\ref{sec:powers} use a first-order operator
to impose conditions on analytic solutions. Sections~\ref{sec:divisors}
and~\ref{sec:records} give a separate proof of
Theorem~\ref{th:excess}. The latter construction starts with the
divisors $j-\alpha$ of the Euler operator $t\dd-\alpha$ and removes
the singularity at zero while retaining their effect on growth.

\section{A first-order equation with one condition}\label{sec:inverse}

Write $f_i=[t^i]f$ and use the convention that an empty product equals
one. The homogeneous solution of $z'-tz/2=0$ with value one at zero is
$\exp(t^2/4)$. Its coefficients at $2j$ have norm
$\abs{4}^{-j}\abs{j!}^{-1}$, which grows exponentially since
$v_p(j!)\ge\lfloor j/p\rfloor$. Consequently an analytic solution of
the inhomogeneous equation, if it exists, is unique. To find it, the
recursion must be read from high indices to low ones.

\begin{lemma}\label{lem:inverse}
For $f=\sum f_it^i\in\A$ put
\begin{equation}\label{eq:R}
 (Rf)_i=-\sum_{k\ge0}2^{k+1}
             \prod_{r=1}^k(i+2r)\, f_{i+2k+1},
 \qquad Rf=\sum_{i\ge0}(Rf)_it^i .
\end{equation}
Then $R$ maps $\A$ into $\A$ and each $\F_\delta$ into itself.
The equation $(\dd-t/2)z=f$ has a solution in $\A$ precisely when
\[
                   \Phi(f):=f_0-(Rf)_1=0 .
\]
In that case $z=Rf$ and $z\in\F_\delta$ if and only if $f\in\F_\delta$.
\end{lemma}

\begin{proof}
The equations of positive degree give
\begin{equation}\label{eq:step}
                 z_i=2(i+2)z_{i+2}-2f_{i+1}\qquad(i\ge0).
\end{equation}
At an odd prime each block of $p$ successive factors $i+2r$ contains
a multiple of $p$. At $2$ the powers of $2$ in \eqref{eq:step} already
give the decay. Thus
\[
 \left|2^k\prod_{r=1}^k(i+2r)\right|\le
 \begin{cases}
 p^{-\lfloor k/p\rfloor}&p\ne2,\\
 2^{-k}&p=2.
 \end{cases}
\]
In either case the bound is at most $C\eta^k$ for some $\eta<1$,
independent of $i$. Choose $s>1$ arbitrarily close to one with
$\eta s^2<1$. For analytic $f$ we have $\abs{f_j}\le C_s s^j$.
The terms in \eqref{eq:R} are bounded by $CC_s s^{i+1}(\eta s^2)^k$,
so the series converges and defines an analytic function. The same
estimate makes the remainder after $k$ substitutions in
\eqref{eq:step} tend to zero for any analytic $z$.

For $f\in\F_\delta$, use
$i+2k+2\le(i+1)(2k+2)$ and
$\sup_k\eta^k(2k+2)^\delta<\infty$ instead. Conversely $\dd$ preserves
$\F_\delta$ because $\abs{j+1}\le1$. Finally, \eqref{eq:R} satisfies
\eqref{eq:step} by shifting the summation index. The one unused
equation is $z_1=f_0$.
\end{proof}

\begin{proposition}\label{prop:three}
Equation \eqref{eq:first} has a one-dimensional analytic solution
space at every prime. All its nonzero analytic solutions have
logarithmic growth exactly one.
\end{proposition}

\begin{proof}
The possible right sides $f=(\dd-t/2)z$ are $a+bL$, where
$L=\sum_{j\ge1}t^j/j$. Since $R1=0$, we have $\Phi(1)=1$.
Hence precisely the multiples of $L-\Phi(L)$ lift. The coefficient
of $L$ at $j$ has norm at most $j$ and at $j=p^h$ has norm $p^h$.
Subtracting a constant leaves both the upper bound for positive
indices and these equalities unchanged. Apply Lemma~\ref{lem:inverse}.
\end{proof}

The factor $1/2$ in \eqref{eq:first} was chosen for the prime two.
For $z'-tz=f$ the odd indices in the backward recursion would
encounter only odd integers. The extra factor of two in
\eqref{eq:step} makes the same argument work for both parities.

\section{Selecting a subspace of solutions}\label{sec:selection}

One additional coordinate can impose several independent conditions.
The exponent $\ell$ below leaves precisely $\ell$ low-degree equations
unused by the backward recursion.

\begin{theorem}\label{th:selection}
Let $Y'=MY$ be a bounded system over $K$ with analytic space $H$, and
let $V\subset H$ have codimension $\ell\ge1$. There are a scalar
$\lambda\in K$ and a polynomial row $B(t)$ over $K$ of degree less
than $\ell$ such that projection onto $Y$ identifies the analytic
solutions of
\begin{equation}\label{eq:select}
                 Y'=MY,\qquad z'=\lambda t^\ell z+B(t)Y
\end{equation}
with $V$. Under this identification the solutions of growth at most
$\delta$ correspond exactly to $V\cap H_\delta$ for every $\delta\ge0$.
If $M$ is rational, so is the enlarged system.
\end{theorem}

\begin{proof}
Write $d=\ell+1$, choose $\abs\lambda>1$ and first use an arbitrary
$f\in\A$ in place of $BY$. The coefficient equations are
\[
               jz_j=\lambda z_{j-d}+f_{j-1}\quad(j\ge1),
\]
where negative indices give zero. The equations with $j\ge d$ force
\[
 z_i=-\sum_{k\ge0}\lambda^{-k-1}
            \prod_{r=1}^k(i+rd)\, f_{i+(k+1)d-1}.
\]
The multiplier is at most $\abs\lambda^{-k-1}$ in norm. Taking
$1<s<\abs\lambda^{1/d}$ in the preceding proof gives convergence,
uniqueness and preservation of every $\F_\delta$. For $1\le j<d$
we still need $jz_j=f_{j-1}$. Equivalently,
\[
 \Phi_j(f)=\sum_{k\ge0}\lambda^{-k}
       \prod_{r=0}^{k-1}(j+rd)\, f_{j+kd-1}=0
                \qquad(1\le j\le\ell).
\]

Consider the linear map from polynomial rows of degree $<\ell$ to
$(H^*)^\ell$ given by $B\mapsto(Y\mapsto\Phi_j(BY))_{j=1}^\ell$.
As $\lambda^{-1}\to0$ its matrix tends entrywise to the matrix for
\[
                    B\longmapsto (Y\mapsto[t^{j-1}]BY)_{j=1}^\ell.
\]
Indeed, take a fixed basis in each space and use the geometric bound
above with $s$ fixed. The limiting map is surjective. Having chosen
$B_0,\ldots,B_{j-2}$, we can prescribe the $j$th form by choosing
$B_{j-1}$, since its contribution is $B_{j-1}Y(0)$ and evaluation
at zero is injective. Earlier forms are unchanged.

A nonzero maximal minor stays nonzero for all sufficiently large
$\abs\lambda$. Choose $B$ realizing a basis of the annihilator of
$V$. Each $Y\in V$ then has a unique analytic lift. Since $B$ is
bounded, the estimate for the lift proves the assertion on growth.
\end{proof}

For example, adjoining one coordinate to the system $x'=0$,
$y'=x/(1-t)$ can select any line in the span of $(0,1)$ and $(1,L)$.
Selecting the former gives a bounded line. Every other choice gives a
line of growth one. Theorem~\ref{th:selection} allows the coefficients
to depend on the chosen line and on $K$. For a single rational equation
valid at all primes it is enough to exclude the first line.

\section{All the growth jumps in one scalar equation}\label{sec:powers}

The powers of $L$ have a useful feature. At a suitable coefficient
there is just one term of largest norm in the product, even when
the exponent is divisible by $p$.

\begin{lemma}\label{lem:power}
For integers $a\ge1$ and $h\ge0$,
\[
                   \abs{[t^{ap^h}]L^a}=p^{ah}.
\]
Every nonzero polynomial in $L$ of degree $a$ has growth exactly $a$.
\end{lemma}

\begin{proof}
A term at $t^N$ corresponds to an ordered sum
$i_1+\cdots+i_a=N$ of positive integers. Its norm satisfies
\[
            p^{\sum v_p(i_j)}\le\prod i_j\le(N/a)^a .
\]
This gives the upper bound. At $N=ap^h$ equality holds for
$i_1=\cdots=i_a=p^h$ and the arithmetic-geometric mean inequality
is strict for every other term. Thus no cancellation is possible.
For a polynomial of degree $a\ge1$ the contribution of the lower
powers is $O((ap^h+1)^{a-1})$, eventually smaller than the leading
term in norm. The constant case is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:scalar}]
First let $m=n+2$. Since $(1-t)\dd L=1$ and $L=t+O(t^2)$, in the
formal coordinate $L$ the operator $(1-t)\dd$ is differentiation.
Putting $f=(\dd-t/2)z$ in \eqref{eq:family} therefore gives
$f\in K[L]$ of degree at most $n$. All these $f$ are analytic.
By Lemma~\ref{lem:inverse} the space of liftable right sides has basis
\[
                         L^a-\Phi(L^a),\qquad 1\le a\le n .
\]
The largest index occurring with nonzero coefficient in a linear
combination gives its growth by Lemma~\ref{lem:power}. The lift
preserves that growth.

Each remaining factor $\dd-1$ is invertible on $\A$. Indeed the
unique analytic solution of $u'-u=g$ is given by
\[
              u_i=-\sum_{k\ge0}(i+1)\cdots(i+k)\,g_{i+k}.
\]
The product is divisible by $k!$, so its norm is at most
$p^{-\lfloor k/p\rfloor}$. As in Lemma~\ref{lem:inverse} the series
and the vanishing of the residual term follow by a geometric bound.
The inverse and the operator both preserve every $\F_\delta$.

Finally the leading coefficient is $(1-t)^n$, a unit in $\B$.
The vector $(z,z',\ldots,z^{(m-1)})$ belongs to $\F_\delta^m$ exactly
when $z\in\F_\delta$. This proves the assertion for the companion
system.
\end{proof}

\section{Small divisors at an ordinary point}\label{sec:divisors}

The equation $(t\dd-\alpha)z=(1-t)^{-1}$ would give the coefficients
$1/(j-\alpha)$ directly. It is singular at zero. To make zero ordinary,
add a small multiple of a second derivative. There is a second
requirement at infinity. The coefficient of the second derivative
should have degree two, so we add a quadratic term in the Euler
operator as well.

Fix $p$, put $c=p^3$, $\theta=t\dd$ and let
$\alpha\in\Z_p\setminus\Z_{\ge0}$. Set
\begin{equation}\label{eq:T}
 T_\alpha=c\dd^2-(\theta-\alpha)(1+c\theta),\qquad
               \dd\big((1-t)T_\alpha z\big)=0 .
\end{equation}
Write
\[
              b_j=v_p(j-\alpha),\qquad h(N)=\max_{0\le j\le N}b_j .
\]
The condition $h(N)=o(N)$ says precisely that
$\abs{j-\alpha}^{1/j}\to1$ as $j\to\infty$.
It is the one-sided condition relevant to nonnegative powers.
Robba's non-Liouville condition \cite[\S5.3]{R} tests both signs.
Here we need only the factors occurring in the Taylor recursion.

\begin{theorem}\label{th:norm}
Equation \eqref{eq:T} has a nonzero solution in $\A$ if and only if
$h(N)=o(N)$. In this case the analytic solution space is a line.
Its generator $z=\sum u_jt^j$ normalized by $(1-t)T_\alpha z=1$
satisfies
\begin{equation}\label{eq:norm}
          \max_{j\ge0}\abs{u_j}R^j=\max_{j\ge0}p^{b_j}R^j
                         \qquad(p^{-1/2}<R<1).
\end{equation}
In particular $z\in\F_\delta$ if and only if
$p^{b_j}=O((j+1)^\delta)$.
\end{theorem}

Put $d_j=(j-\alpha)(1+cj)$, so $\abs{d_j}=p^{-b_j}$. For
$(1-t)T_\alpha z=a$ the equations are
\begin{equation}\label{eq:back}
              d_j u_j=c(j+1)(j+2)u_{j+2}-a .
\end{equation}
Each backward step gains three powers of $p$ from $c$ but loses
$b_j$ powers from $d_j$. The reason a single large $b_j$ can control
the entire solution is that the other losses have a uniform sum bound.

\begin{lemma}\label{lem:one}
Choose $r$ with $b_{j+2r}$ maximal among
$b_j,b_{j+2},\ldots,b_{j+2k}$. Then
\[
              \sum_{\substack{0\le i\le k\\i\ne r}} b_{j+2i}
              \le k v_p(2)+v_p(r!(k-r)!)\le 2k.
\]
\end{lemma}
\begin{proof}
For $i\ne r$ both $j+2i-\alpha$ and $j+2r-\alpha$ are divisible by
$p^{b_{j+2i}}$. Their difference gives
$b_{j+2i}\le v_p(2(i-r))$. Sum and use $r!(k-r)!\mid k!$ and
$v_p(k!)=\sum_{\nu\ge1}\lfloor k/p^\nu\rfloor\le k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:norm}]
We first prove that the kernel of $T_\alpha$ on $\A$ is zero for
every allowed $\alpha$. After $k$ substitutions in \eqref{eq:back}
the multiplier of $u_{j+2k}$ has norm at most
\begin{equation}\label{eq:tail}
                    p^{-k+h(j+2k)}
\end{equation}
by Lemma~\ref{lem:one}, even if we include the extra divisor $d_{j+2k}$
in the denominator of the bound. Let $N_b$ be the least nonnegative
residue of $\alpha$ modulo $p^b$. Infinitely many $b$ satisfy
$N_b\ge p^{b-1}$ because the digits of $\alpha$ do not terminate.
Also $h(N_b-1)<b$. For fixed $j$ take
$k=\lfloor(N_b-1-j)/2\rfloor$ along these $b$. Then $b=o(k)$, so
\eqref{eq:tail} times the norm of any analytic tail coefficient tends
to zero. When $a=0$ this gives $u_j=0$ for every $j$.

Suppose now $h(N)=o(N)$. With $a=1$ the backward expansion is
\begin{equation}\label{eq:series}
                u_j=-\sum_{k\ge0}
                  \frac{c^k(j+1)\cdots(j+2k)}
                       {d_jd_{j+2}\cdots d_{j+2k}} .
\end{equation}
The norm of the $k$th summand is at most
$p^{-k+\max_{0\le i\le k}b_{j+2i}}$. This tends to zero for fixed $j$,
so the coefficients exist and satisfy \eqref{eq:back}. To see the
growth without losing a constant, fix $p^{-1/2}<R<1$ and put
$S=\max_i p^{b_i}R^i$. The maximum exists since $b_i=o(i)$.
Multiplying the bound for the $k$th summand by $R^j$ gives at most
\[
                         (p^{-1}R^{-2})^k S .
\]
Thus the series is analytic on the open disc. At any $j$ attaining
$S$ the first summand has weighted norm $S$ and the entire remaining
sum has strictly smaller weighted norm. This proves \eqref{eq:norm}.

Conversely let an analytic solution with $a=1$ be given.
We claim that for all sufficiently large $j$,
\begin{equation}\label{eq:large}
                 p^{b_j}>2j\quad\Longrightarrow\quad
                 \abs{u_j}=p^{b_j}.
\end{equation}
Indeed for $1\le i\le j$ the assumption gives
$b_{j+2i}=v_p(2i)$. In \eqref{eq:back} leave $d_j u_j$ on the left
and substitute until the remaining term involves $u_{3j}$.
After the constant $-1$, the contribution with $k$ powers of $c$,
$1\le k<j$, has norm at most
\[
          p^{-3k+\sum_{i=1}^k v_p(2i)}\le p^{-k}.
\]
The last term has norm at most $p^{-j}\abs{u_{3j}}$, which tends to
zero. This proves \eqref{eq:large}. If $h(N)$ were not $o(N)$, taking
maximizing indices would give unbounded $j$ with $b_j\ge\epsilon j$
for some $\epsilon>0$. Equation \eqref{eq:large} contradicts analyticity.

Finally, for a nonnegative sequence $w_j$ the condition
$w_j=O((j+1)^\delta)$ is equivalent to
$\sup_j w_j R^j=O((1-R)^{-\delta})$ as $R\uparrow1$. In one direction
use $R^j\le e^{-j(1-R)}$ and boundedness of $x^\delta e^{-x}$ for
$x\ge0$. In the other take $R=e^{-1/(j+1)}$.
Apply this equivalence to both sides of \eqref{eq:norm}.
\end{proof}

\section{Prescribing large coefficients}\label{sec:records}

The first $q$ digits of $\alpha$ determine a small divisor at its
least residue modulo $p^q$. We can postpone the next nonzero digit
until the present divisor is as small as required. The only constraint
for convergence is that the waiting time be sublinear in the index.

\begin{proof}[Proof of Theorem~\ref{th:excess}]
Start with an integer $n_0\ge16$ and put, for $i\ge0$,
\[
 q_i=\left\lceil\sqrt{n_i}+\log_p D_{n_i}\right\rceil+i+2,
 \qquad n_{i+1}=n_i+p^{q_i},\qquad \alpha=\lim_i n_i\quad\text{in }\Z_p .
\]
We have $p^{q_i}>n_i$ since $2^{\sqrt x}\ge x$ for $x\ge16$.
Thus $n_i$ at least doubles and $q_i=o(n_i)$. Also
$\sqrt{n_{i+1}}\ge 2^{q_i/2}>q_i$ for $q_i\ge6$, so the $q_i$ increase
strictly. It follows that $b_{n_i}=q_i$. The least residue of $\alpha$
modulo $p^{q_i+1}$ is $n_{i+1}$, since
$n_{i+1}<2p^{q_i}\le p^{q_i+1}$. In particular $\alpha$ is not a
nonnegative integer and
\[
                       h(N)=q_i\qquad(n_i\le N<n_{i+1}).
\]
Hence $h(N)=o(N)$. By Theorem~\ref{th:norm} and \eqref{eq:large},
for all sufficiently large $i$ the normalized solution satisfies
\[
             \frac{\abs{u_{n_i}}}{D_{n_i}}
               =\frac{p^{q_i}}{D_{n_i}}\ge p^{\sqrt{n_i}+i+2}.
\]

It remains to check the singularities. Expanding the operator gives
\[
 T_\alpha z=c(1-t^2)z''-(1+c-c\alpha)tz'+\alpha z .
\]
The leading coefficient of the third-order equation is
$c(1-t)(1-t^2)$, whose reciprocal is a bounded power series on the disc. At $t=1$ the leading coefficient vanishes
twice and the coefficient of $z''$ vanishes at least once. At $-1$
the leading coefficient has a simple zero. Thus after division the
coefficients of $z'',z',z$ have poles of order at most $1,2,3$,
respectively. At infinity the polynomial coefficients in descending
derivative order have degrees at most $3,2,1,0$, with equality for
the first. Explicitly, the frame $(z,(t-a)z',(t-a)^2z'')$ at a
finite pole $a$ has at most a simple pole in its system matrix.
The frame $(z,tz',t^2z'')$ has the same property in the coordinate
$1/t$ at infinity. These are regular singularities.

Add $n-1$ copies of $w'=0$ and $m-n-2$ copies of
$w'=w/(p(1-t))$. The latter equation has no nonzero analytic solution,
since the ratio of successive coefficients is $(j+1/p)/(j+1)$ of
norm at least $p$. These summands have only regular singularities.
The total rank is $m$ and the analytic dimension is $n$. All estimates
apply over $K$ with the same normalization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:classification}]
For $n=m$ and $n=m-1$ apply the positive results recalled in the
introduction and proved in Appendix~\ref{sec:positive}.
For $n\le m-2$, Theorem~\ref{th:excess} with $D_j=(j+1)^{n-1}$
gives failure even in the regular singular class.
\end{proof}

\subsection{Prescribing the endpoint}

In the presence of a Frobenius structure, Ohkubo proves rationality
and right continuity for the special log-growth filtration
\cite[Theorem~3.7(i)]{Frob}. No Frobenius structure is assumed here.
In the preceding rank-three family the location of the jump and the
inclusion of its endpoint can be varied separately.

\begin{corollary}\label{cor:jump}
Fix a prime $p$ and a real number $\gamma\ge1$. For either choice
of interval $I=[\gamma,\infty)$ or $I=(\gamma,\infty)$ there is an
equation \eqref{eq:T} over $\Q_p(t)$ with a one-dimensional analytic
solution space $H$ such that
\[
                    \{\delta\ge0:H_\delta=H\}=I .
\]
The equation is ordinary at zero and has only regular singularities.
\end{corollary}

\begin{proof}
Start with $n_0\ge 2$ and set
\[
 q_i=1+\left\lceil\gamma\log_p n_i + e_i\right\rceil,\qquad
 n_{i+1}=n_i+p^{q_i},
 \qquad
 e_i=\begin{cases}
 0 &\text{for the closed endpoint},\\
 \sqrt{\log_p n_i} &\text{for the open endpoint}.
 \end{cases}
\]
Since $p^{q_i}\ge p n_i$, the indices increase by a factor greater
than $p$ and the integers $q_i$ increase strictly. As before,
$\alpha=\lim_i n_i$ in $\Z_p$ satisfies
$h(N)=b_{n_i}=q_i$ on $n_i\le N<n_{i+1}$. In particular
$h(N)=o(N)$. By Theorem~\ref{th:norm}, membership in $\F_\delta$
is equivalent to boundedness of $p^{q_i}/(n_i+1)^\delta$.
Indeed the largest numerator on each of these intervals is already
attained at its first index. Now
\[
                   p n_i^\gamma p^{e_i}\le p^{q_i}
                         \le p^2 n_i^\gamma p^{e_i}.
\]
In the second case $p^{e_i}$ tends to infinity more slowly than
every positive power of $n_i$. This gives exactly the two endpoint
conventions. The pole calculation for \eqref{eq:T} is independent
of $\alpha$.
\end{proof}

For example, choosing $\gamma=\sqrt2$ with the closed endpoint
gives an irrational growth order. Taking $\gamma=1$ with the open
endpoint gives an analytic line lying in every $\F_{1+\epsilon}$
for $\epsilon>0$ but missing $\F_1$ except for zero.

\subsection*{A question about the field of definition}
The family \eqref{eq:family} has rational number coefficients and
finite growth orders. In \eqref{eq:T} we chose the $p$-adic digits
of an exponent freely. This distinction suggests asking whether every
analytic solution of a regular singular scalar equation over $\Q(t)$,
ordinary at zero with bounded companion matrix on the disc, belongs
to some $\F_\delta$ with $\delta<\infty$. The exponent here could
depend on the equation and the prime. The small divisors in our
construction cannot give arbitrary growth with algebraic $\alpha$.
Indeed, for a minimal polynomial $P\in\Z[X]$ of such an $\alpha\in\Z_p$,
$P(j)$ is divisible by $j-\alpha$ in $\Z_p$. For $P(j)\ne0$ this gives
$p^{b_j}\le |P(j)|_{\mathbb R}=O((j+1)^{\deg P})$.

\begingroup
\raggedright

\endgroup
\appendix

\section{Why one missing solution is different}\label{sec:positive}

We give a direct proof of the cases of Dwork and Ohkubo cited in
Section~1. First we estimate Taylor expansion on the span of $n$
analytic solutions. Each time we remove a solution we pay for a
single integration. This accounts for the exponent $n-1$.
To use the estimate at zero we need bounded generators of the span.
With one solution missing, a single large Taylor coefficient will
supply them.

\subsection{Taylor expansion on the solution space}

For $0<r<1$ use the norm $\norm f_r=\max_i\abs{f_i}r^i$ on $\A$.
It is multiplicative. In the coefficient at the sum of the least
maximizing indices, the product of the two corresponding terms
strictly dominates the other terms. Extend the norm by quotients
to the fraction field $E$ of $\A$. For Taylor polynomials modulo
$u^{N+1}$ over $E$ write
\[
            \norm G_{r,N}=\max_{0\le j\le N} r^j\norm{[u^j]G}_r .
\]
This norm is submultiplicative. Taylor substitution $\tau f=f(t+u)$
satisfies $\norm{\tau f}_{r,N}=\norm f_r$. Indeed the binomial
coefficients are integral, and for a reciprocal one factors out the
constant coefficient in $u$ and uses the finite geometric series.
These proofs apply also to Laurent series whose weighted coefficients
tend to zero at both ends. In particular $\norm{f'}_r\le r^{-1}\norm f_r$.

Let $F$ be the $m$ by $n$ matrix of a basis of $H$. Its columns are
independent over $E$, since they are independent at zero. Define
\[
        P_0=I,\qquad (j+1)P_{j+1}=P_j'+P_j M,\qquad
        P(u)=\sum_{j\ge0}P_j u^j .
\]
Repeated differentiation gives $\tau F=P(u)F$.
In general $P$ solves $\dd_u P=(\tau M)P$ with $P(0)=I$ in the
variable $u$. Indeed $\dd_u P=\dd_t P+PM$ by recursion, and the
difference $\dd_u P-(\tau M)P$ satisfies the same recursion in $u$
with zero initial value. Each fixed $P_j$ has bounded entries when
$M$ does. We use $P$ through degree $N$ and differential identities
through degree $N-1$.

\begin{lemma}\label{lem:transport}
Fix $1/2<r<1$ and a real $L_0\ge\max(2,\norm M_r)$.
For $v$ in the $E$-span of the columns of $F$, held constant in $u$,
\[
           \norm{P(u)v}_{r,N}\le K_N\norm v_r,\qquad
           K_N=\big(L_0(N+1)\big)^{n-1}.
\]
The estimate holds for any $n$ independent solution columns over $E$,
with coefficient matrix over $E$.
\end{lemma}

\begin{proof}
Take one such column $f$ and permute rows so its first component $s$
has largest norm. Let $S$ have first column $f/s$ and remaining
columns the corresponding columns of the identity. Both $S$ and
$S^{-1}$ have norm one. The coefficient matrix in this basis is
\[
             S^{-1}MS-S^{-1}S'=
                  \begin{pmatrix}s'/s & b\\0&D\end{pmatrix}
\]
of norm at most $L_0$. The new Taylor matrix is $(\tau S)^{-1}PS$,
as follows by differentiation in $u$. In the first direction its
factor is $\sigma=\tau s/s$, with $\sigma$ and its inverse of norm
one. This proves the assertion for $n=1$.

In the new basis the lower projections of the other $n-1$ columns
are independent solutions for $D$. Write $(x(u),y(u))^t$ for the
transported vector in block coordinates. Induction bounds
$\norm y_{r,N}$ by $(L_0(N+1))^{n-2}\norm v_r$. The first equation is
\[
                     \dd_u(x/\sigma)=\sigma^{-1}(\tau b)y .
\]
Integration with zero constant term through degree $N$ costs at most
$N+1$, because $\abs{1/j}\le j$ and $r<1$. Adding the initial value
and returning to the original basis proves the estimate.
\end{proof}

In the solvable case the Taylor estimate applies to every initial
vector. For fewer columns, evaluating a vector in their span at zero
may introduce a denominator. The following determinant identity gives
bounded representatives for the initial values we need.

\begin{lemma}\label{lem:minors}
If every maximal minor of $F$ is bounded, then $H_{n-1}=H$.
\end{lemma}
\begin{proof}
Choose $n$ rows giving a square matrix $U$ invertible at zero.
The entries of $Q=F\operatorname{adj}(U)$ are signed maximal minors
or zero. The columns of $Q$ belong to the span in
Lemma~\ref{lem:transport}. Take $L_0$ fixed for all $r$ and obtain
\[
       \norm{P_N(0)Q(0)}\le\norm{P_N Q}_r
                         \le r^{-N} K_N\norm Q_r .
\]
Let $r\uparrow1$ for fixed $N$. Since $P_N(0)F(0)=[t^N]F$ and
$\operatorname{adj}(U(0))$ is invertible, the coefficient norm is
$O((N+1)^{n-1})$.
\end{proof}

For $n=m$ the span is all of $E^m$. Apply
Lemma~\ref{lem:transport} directly to the columns of the identity
and let $r\uparrow1$ to bound $P_N(0)$. This proves the solvable case.

\subsection{Recovering a hyperplane}

Suppose $n=m-1$. The formal fundamental matrix with initial value
$I$ has coefficients $P_N(0)$. Some column fails to be analytic on
the disc. Hence for a fixed $a>1$ we have $\norm{P_N(0)}>a^N$
along an unbounded sequence of $N$.

For a bounded series put $\norm f_1=\lim_{r\uparrow1}\norm f_r$.
This is its coefficient supremum. Fix $L_0\ge\max(2,\norm M_1)$.
For one of the indices above write
\[
                     K_* = K_N,\qquad J=(N+1)L_0(2K_*)^n .
\]
Since $K_*J$ grows polynomially in $N$, we can choose $N$ so that
an entry $b$ of $P_N$ of largest boundary norm has
$\norm b_1>64K_*J$. Permute coordinates so that $b$ is in the
last column and write its row as $(C,b)$. For all $r$ sufficiently
close to one we then have
\begin{equation}\label{eq:constants}
  r^{-N}<2,\qquad \norm{b^{-1}}_r<(32K_*J)^{-1},\qquad
             \norm{Z_0}_r\le2,\qquad Z_0=-b^{-1}C .
\end{equation}

For $v=(x,y)^t$ in the solution span, with $y$ scalar,
Lemma~\ref{lem:transport} gives
$\norm{Cx+by}_r\le2K_*\norm v_r$. From
$y=Z_0x+b^{-1}(Cx+by)$ it follows that
$\norm v_r\le2\norm x_r$. The projection to $x$ is injective and
hence bijective by dimension. Write the span as $y=Zx$ and put
$S_W=\binom I W$ for any row $W$. We have
\begin{equation}\label{eq:near}
             F=S_Z U,\qquad \norm Z_r\le2,\qquad
             \norm{Z-Z_0}_r\le(8J)^{-1},
\end{equation}
where $U$ consists of the first $n$ rows of $F$ and is invertible over $E$.
So far $Z$ is a row of fractions of analytic functions. Bounds on
quotient norms alone do not exclude poles on a sequence of circles
approaching the boundary.

\begin{lemma}\label{lem:annulus}
The row $Z$ is represented by a single Laurent expansion on some
annulus $r_0<|t|<1$.
\end{lemma}
\begin{proof}
Write $(A,B)$ for the top $n$ rows of $M$. For a trial row $W$
let $T_W$ be the Taylor matrix of $A+BW$ through degree $N$.
Since $U'=(A+BZ)U$, we have
\[
          T_Z=(\tau U)U^{-1},\qquad (\tau S_Z)T_Z=P S_Z.
\]
Let $\mathcal R(W)$ be the row at the position of $(C,b)$ in
$[u^N]((\tau S_W)T_W)$. Then $\mathcal R(Z)=C+bZ$. Thus $Z$ is a
fixed point of the map
\begin{equation}\label{eq:iterate}
                     W\longmapsto Z_0+b^{-1}\mathcal R(W).
\end{equation}
This expression uses the trial row and its derivatives with no
division by a function of that row.

We claim that \eqref{eq:iterate} contracts the ball
$\norm{W-Z}_r\le1/(2J)$ uniformly for the radii in
\eqref{eq:constants}. The estimate on $P S_Z$ gives
$\norm{T_Z}_{r,N}\le2K_*$. Since $\det T_Z=\tau(\det U)/\det U$
has inverse of norm one, the adjugate gives
$\norm{T_Z^{-1}}_{r,N}\le(2K_*)^{n-1}$.

For $V_W=T_Z^{-1}T_W$, variation of constants gives
\[
 V_W=I+\int_0^u T_Z^{-1}(\tau B)\tau(W-Z)T_Z V_W\,du .
\]
Here integration is formal in the Taylor variable and the result
is truncated through degree $N$. The linear operator on $V_W$
has norm at most $J\norm{W-Z}_r\le1/2$. It follows that
$\norm{V_W}_{r,N}\le1$. Subtracting the identities for $W$ and
$\widetilde W$ gives
\[
       \norm{V_W-V_{\widetilde W}}_{r,N}\le J\norm{W-\widetilde W}_r.
\]
Multiplication by $T_Z$ costs at most $2K_*$. The column block
$\tau S_W$ has norm at most two and extracting a coefficient costs
at most $r^{-N}<2$. Applying the product difference formula yields
\[
       \norm{\mathcal R(W)-\mathcal R(\widetilde W)}_r
                       \le8K_*J\norm{W-\widetilde W}_r .
\]
By \eqref{eq:constants} the contraction factor is at most $1/4$.

It remains to check that iteration uses the same expansion at all
radii. By discreteness, the coefficient supremum of $b$ is attained.
Its first coefficient of maximal norm gives a strictly dominant
monomial for all $r$ sufficiently close to one. Factoring it out and
expanding the reciprocal geometrically gives one Laurent expansion
of $b^{-1}$ there. Thus $Z_0$ and every iterate have Laurent expansions
on the same annulus. Only sums, products, derivatives and divisions
by nonzero scalars enter the construction of $T_W$.

By \eqref{eq:near} the iteration starts inside the ball.
At each such $r$ the iterates are Cauchy for the weighted coefficient
norm. Their coefficientwise limits are independent of $r$ and the
weighted tails tend to zero, by approximation by a fixed iterate.
This gives one Laurent series on the annulus. At each radius
the fraction-field norm agrees with the norm of any such expansion,
by multiplicativity after clearing the denominator. Multiplying by $\det U$
identifies it with the original quotient, since after multiplication
the difference from $Z\det U$ has norm zero.
\end{proof}

\subsection{The determinant}

Let $d=\det U$. On the annulus of Lemma~\ref{lem:annulus} we have
\[
                       d'/d=\operatorname{tr}(A+BZ).
\]
In particular the right side has a single Laurent expansion.
At a radius with unique dominant monomial $a_i t^i$ of $d$, write
$d=a_i t^i(1+h)$ with $\norm h_r<1$. Then
\[
                    d'/d=i/t+\big(\log(1+h)\big)' .
\]
The logarithm converges in the norm at $r$ since $\abs{1/j}\le j$.
The derivative of a Laurent series has zero coefficient at $t^{-1}$.
Thus $i$ is the coefficient at $t^{-1}$ of the fixed trace above.
Since $K$ has characteristic zero, this determines the integer $i$
independently of the radius. Ties occur at at most countably many
radii, so along a sequence tending to one we have
$\norm d_r=\abs{a_i}r^i$ with this same $i$. Hence $d$ is bounded.
Every maximal minor of $F=S_ZU$ is $d$ times a minor of $S_Z$,
bounded near the boundary by \eqref{eq:near}. Lemma~\ref{lem:minors}
now gives $H_{n-1}=H$ when $n=m-1$.
\end{document}